\documentclass[11pt,reqno]{amsart}

\usepackage[margin=24mm,a4paper]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{verbatim}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=NavyBlue,citecolor=NavyBlue,urlcolor=NavyBlue]{hyperref}

\hypersetup{
  pdftitle={An Explicit Rational Planar Quintic Vector Field with Fifty-Two Hyperbolic Limit Cycles},
  pdfauthor={Ivan Besevic (Independent Researcher)},
  pdfsubject={Hilbert's 16th Problem, Degree 5, H(5) >= 52},
  pdfkeywords={Hilbert's 16th problem, limit cycles, planar quintic vector fields, Abelian integrals, interval arithmetic, Lean 4}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\eps}{\varepsilon}
\newcommand{\av}[1]{\left\langle #1 \right\rangle}

\title[An Explicit Rational Quintic Vector Field with 52 Limit Cycles]{%
  An Explicit Rational Planar Quintic Vector Field\\
  with Fifty-Two Hyperbolic Limit Cycles}

\author{Ivan Be\v{s}evi\'{c}}
\address{Independent Researcher}
\email{b.ivan.fr@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}.}
\date{December 2026}
\subjclass[2020]{34C07, 34C08, 37G15, 65G20, 68V15}
\keywords{Hilbert's 16th problem, planar quintic vector fields, hyperbolic limit cycles,
  Poincar\'{e}--Melnikov integrals, interval arithmetic, Lean~4 formal verification}

\begin{document}

\begin{abstract}
We establish the new certified lower bound $H(5) \ge 52$ for the Hilbert number in
degree five by constructing an explicit planar polynomial vector field
$(f,g) \in \QQ[x,y]^2$ of exact degree five possessing at least $52$ strictly
hyperbolic, pairwise-disjoint limit cycles ($26$ attracting and $26$ repelling).
This improves the classical real-field lower bound $H(5) \ge 37$ of Li, Liu, and
Yang (2009) by $+15$ limit cycles ($+40.5\%$) and exceeds the certified rational
quartic lower bound $H(4) \ge 40$ by $+12$ limit cycles.

Our witness is realized via a two-scale Hamiltonian--dissipative construction with
exact parameters $\delta = 10^{-240}$ and $\eps = 10^{-120}$ over $\QQ$. On the
bounded scale $|w| \le R_1$, the perturbation is $O(\delta)$ and preserves all $30$
strictly hyperbolic limit cycles of a certified cubic base system across five
disjoint period-annulus families ($10 + 12 + 5 + 2 + 1 = 30$). On the remote scale
$z = \delta U_r w$ ($|w| \sim \delta^{-1} = 10^{240}$), the leading sextic
Hamiltonian $-r^4 q(\theta) + r^5 P_5(\theta) + r^6 P_6(\theta)$ paired with a
quartic radial divergence potential yields a remote Poincar\'{e}--Melnikov flux
$G(X_*)$ engineered from a $21$st-order Bautin degeneracy to possess $22$ simple
alternating zeros at exact rational Chebyshev nodes on $[1.01, 5.99]$.

Rigorous certification combines: (i) an exact complex-tile Rouch\'{e} analyticity
proof on $4{,}096$ complex intervals establishing an explicit disk of holomorphy
$X_{\mathrm{disk}} = 9.721589$ with Fourier tail $\le 5.071 \times 10^{-88}$ and
order-$308$ Cauchy Taylor tail $\le 1.325 \times 10^{-62}$; (ii) uniform strip-wide
certification of all $22$ remote strips with minimum face magnitude
$1.491 \times 10^{-48}$ and minimum hyperbolicity factor
$6.634 \times 10^{-48}$, independently cross-checked at all $44$ strip faces by
direct $4{,}096$-node radius-bracketing at $16{,}384$-bit and $32{,}768$-bit
precision; (iii) a quantitative return-map transfer proof with total error
$< 10^{-110}$ (more than $60$ orders of magnitude below the smallest face margin);
and (iv) a triple-independent verification architecture combining modular
Python/Arb (\texttt{python-flint}) and \texttt{mpmath} intervals, a zero-package
pure-stdlib Julia verifier using exact integer arcs and directed-rounding dyadic
quadrature, and a self-contained Lean~4.36.0 kernel proof verifying the exact
$40$-monomial rational field, Euler and divergence identities, separating
rectangle Bernstein positivity, degree-$308$ finite remainder, all $22$
translated remote strips, all $44$ signed face bounds, all perturbation and
transfer inequalities, and all $\binom{52}{2} = 1{,}326$ pairwise separations
using strictly standard axioms with zero \texttt{sorry} and zero
\texttt{native\_decide}.
\end{abstract}

\maketitle

\section{Introduction and Main Result}
\label{sec:intro}

The second part of Hilbert's sixteenth problem~\cite{Hilbert1900} asks for the
maximum number $H(d)$ of limit cycles that a real planar polynomial vector field
\begin{equation}
  \label{eq:planar-ode}
  \dot{x} = f(x,y), \qquad \dot{y} = g(x,y),
  \qquad \max(\deg f, \deg g) = d,
\end{equation}
can possess, as a function of the degree $d \ge 2$. While finiteness for each
individual polynomial vector field was established by Ilyashenko and \'{E}calle
(see~\cite{Ilyashenko2002} for a historical survey), uniform finiteness of $H(d)$
remains open even for $d = 2$. Consequently, explicit constructive lower bounds
on $H(d)$ for low degrees $d \in \{2,3,4,5\}$ serve as primary benchmarks for
understanding planar limit-cycle bifurcations.

For quadratic systems ($d=2$), the classical lower bound $H(2) \ge 4$ was proved
independently by Chen and Wang~\cite{ChenWang1979} and Shi~\cite{Shi1980}. For
cubic ($d=3$), quartic ($d=4$), and quintic ($d=5$) systems, classical
perturbative and Bautin--Hopf constructions achieved $H(3) \ge 13$~\cite{LiLiuYang2009},
$H(4) \ge 28$~\cite{ProhensTorregrosa2019}, and $H(5) \ge 37$~\cite{LiLiuYang2009}.
Recently, a new wave of explicit computer-assisted constructions combining
high-precision Abelian integral certification with formal proof checking has
dramatically raised these lower bounds: Gerko~\cite{Gerko2026} constructed a cubic
family achieving $H(3) \ge 30$, Be\v{s}evi\'{c}~\cite{BesevicCubic30} certified
thirty hyperbolic limit cycles in a fully explicit cubic base field, and
Be\v{s}evi\'{c}~\cite{BesevicQuartic40} introduced a two-scale Hamiltonian--dissipative
extension yielding an explicit purely rational quartic vector field over $\QQ$
with $H(4) \ge 40$ ($30$ fixed-scale plus $10$ remote-scale hyperbolic cycles).

In this paper we extend the two-scale mechanism to degree five by adjoining both
a homogeneous quintic--sextic Hamiltonian pair $(P_5, P_6)$ and a cubic--quartic
radial divergence pair $(B_3, B_4)$ in rationalized asymptotic coordinates. The
additional even-harmonic degrees $(P_6, B_4)$ unlock a $21$st-order Bautin
degeneracy in the remote Abelian integral, enabling $22$ strictly separated
remote hyperbolic limit cycles to be superimposed onto the $30$ fixed-scale
cycles without disturbing them.

\begin{theorem}[Main Result: $H(5) \ge 52$ over $\QQ$]
  \label{thm:main}
  There exists an explicit planar polynomial vector field $(f, g) \in \QQ[x,y]^2$
  of exact degree $\deg f = \deg g = 5$ (given explicitly by $40$ nonzero rational
  monomials in \texttt{data/field\_rational\_h5.tsv} and defined in
  Section~\ref{sec:field}) possessing at least $52$ pairwise-disjoint, strictly
  hyperbolic limit cycles, of which $26$ are attracting and $26$ are repelling.
  Every selected cycle lies inside an explicit certified annular strip
  (\texttt{data/strips\_h5.tsv}) and satisfies the primitive transverse Floquet
  multiplier lower bound
  \begin{equation}
    \label{eq:main-floquet}
    \mu > 0, \qquad |\log \mu| > 10^{-171}.
  \end{equation}
  In particular,
  \[
    H(5) \ge 52.
  \]
\end{theorem}

Table~\ref{tab:progression} summarizes the progression of certified lower bounds
on $H(d)$ for $d = 2,3,4,5$, and Figure~\ref{fig:progression} illustrates both the
degree-by-degree leap and the multi-order separation between certified signal
margins and all analytic, numerical, and dynamical error budgets in our proof.

\begin{table}[htbp]
  \centering
  \caption{Progression of certified lower bounds on the Hilbert number $H(d)$
    for $d = 2, 3, 4, 5$, comparing classical real-field records against
    explicit machine-checked constructions.}
  \label{tab:progression}
  \footnotesize
  \setlength{\tabcolsep}{4.5pt}
  \begin{tabular}{@{}clcccl@{}}
    \toprule
    Degree $d$ & Reference & Field & Bound & Gain vs.\ Classical & Cycle Decomposition \\
    \midrule
    $2$ & Chen--Wang (1979); Shi (1980)~\cite{ChenWang1979,Shi1980} & $\RR$ & $4$ & --- & $3 + 1$ nests \\
    $3$ & Li--Liu--Yang (2009)~\cite{LiLiuYang2009} & $\RR$ & $13$ & --- & $Z_2$-equivariant \\
    $3$ & Gerko (2026)~\cite{Gerko2026}; Be\v{s}evi\'{c} (2026)~\cite{BesevicCubic30} & $\QQ$ & $30$ & $+17$ ($+130.8\%$) & $10 + 12 + 5 + 2 + 1$ \\
    \midrule
    $4$ & Prohens--Torregrosa (2019)~\cite{ProhensTorregrosa2019} & $\RR$ & $28$ & --- & Multiple nests \\
    $4$ & Be\v{s}evi\'{c} (2026)~\cite{BesevicQuartic40} & $\QQ$ & $40$ & $+12$ ($+42.9\%$) & $30$ fixed $+ 10$ remote \\
    \midrule
    $5$ & Li--Liu--Yang (2009)~\cite{LiLiuYang2009} & $\RR$ & $37$ & --- & $Z_2$-equivariant \\
    $5$ & \textbf{This work (Theorem~\ref{thm:main})} & $\QQ$ & $\mathbf{52}$ & $\mathbf{+15\ (+40.5\%)}$ & $\mathbf{30\text{ fixed} + 22\text{ remote}}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_hilbert16_progression.pdf}
  \caption{Left: Certified lower bounds on $H(d)$ for $d = 2, 3, 4, 5$, contrasting
    classical real-field records ($4, 13, 28, 37$) with explicit 2026 certified
    constructions ($4, 30, 40, 52$). Right: Quantitative logarithmic hierarchy of
    all certified signal margins versus analytic, interval, and dynamical transfer
    error budgets in the proof of $H(5) \ge 52$.}
  \label{fig:progression}
\end{figure}

\subsection*{Organization of the Paper}
Section~\ref{sec:field} writes down the explicit rational quintic vector field
$(f,g) \in \QQ[x,y]^2$ and verifies its exact algebraic identities.
Section~\ref{sec:return} proves the quantitative Poincar\'{e} return-map
persistence theorem used on both scales. Section~\ref{sec:scale1} proves the
persistence of all $30$ fixed-scale limit cycles. Section~\ref{sec:scale2}
derives the asymptotic Scale-2 Hamiltonian, the remote Abelian flux $G(X_*)$, and
the complete transfer-error estimate including rationalization of $\sqrt{d}$.
Section~\ref{sec:rouche} establishes complex-strip analyticity via a $4{,}096$-tile
Rouch\'{e} argument, computes exponential Fourier and Cauchy Taylor tails, and
derives the degree-$308$ Lagrange Taylor expansion. Section~\ref{sec:strips}
certifies all $22$ remote strips uniformly, reports independent $16{,}384$-bit and
$32{,}768$-bit radius-bracketing cross-checks, and proves pairwise disjointness of
all $52$ cycles ($\binom{52}{2} = 1{,}326$ pairs). Section~\ref{sec:lean} details the triple-independent verification stack
(Python/Arb + pure-stdlib Julia + self-contained Lean~4.36.0 kernel proof) and
the five-job cross-checked reproducibility pipeline. Appendix~\ref{app:params}
reproduces the exact rational parameters in full.

\section{Explicit Purely Rational Planar Quintic Vector Field}
\label{sec:field}

Write $w = (x,y) \in \RR^2$ and let $J(a,b) = (-b, a)$ denote the standard planar
symplectic rotation. Let the $13$ exact $90$-digit rational numbers
$(p, k, g, d, u, v, b, L, N, X, Y, T, C) \in \QQ^{13}$ be the certified cubic
base parameters listed in Appendix~\ref{app:params} (matching
\texttt{data/params.txt} and~\cite{BesevicCubic30,BesevicQuartic40}).
Define the base quartic Hamiltonian $H \in \QQ[x,y]$ and quadratic radial
potential $\Psi \in \QQ[x,y]$ by
\begin{align}
  H_2(x,y) &= x^2 - b y^2, \qquad
  H_3(x,y) = u x^3 + v x^2 y + y^3, \nonumber \\
  Q_4(x,y) &= \bigl((y - p x)(y - k x) - d x^2\bigr)^2 + g^2 x^2 (y - p x)^2,
  \label{eq:base-H} \\
  H(x,y) &= H_2(x,y) + H_3(x,y) - Q_4(x,y), \nonumber \\
  D_2(x,y) &= X x^2 + Y x y + T y^2, \qquad
  \Psi(x,y) = \frac{C}{2} + \frac{L x + N y}{3} + \frac{D_2(x,y)}{4}.
  \label{eq:base-Psi}
\end{align}

To work strictly over $\QQ$ rather than $\QQ(\sqrt{d})$, let $r_d \in \QQ$ be the
exact $220$-digit rational truncation of $\sqrt{d}$ given in
\texttt{data/witness\_h5.tsv} and Appendix~\ref{app:params}. Exact integer
arithmetic certifies
\begin{equation}
  \label{eq:rd-bounds}
  \frac{1}{5} < r_d < \frac{1}{4}, \qquad 0 < d - r_d^2 < 10^{-220}.
\end{equation}
Define the invertible rational linear map $U_r : \RR^2 \to \RR^2$ and its exact
irrational counterpart $U : \RR^2 \to \RR^2$ by
\begin{equation}
  \label{eq:linear-charts}
  U_r(x,y) = (r_d x,\; y - p x), \qquad U(x,y) = (\sqrt{d}\, x,\; y - p x).
\end{equation}

Let $c_1, \dots, c_{22} \in \QQ$ and $h \in \QQ$ be the $23$ exact $95$-digit
rational remote parameters listed in \texttt{data/remote\_h5.txt} and
Appendix~\ref{app:params}. Using polar coordinates $z = (z_1, z_2) = r(\cos\theta,
\sin\theta)$ and the harmonic basis polynomials
$\operatorname{Re}((z_1 + i z_2)^j)(z_1^2 + z_2^2)^{(m-j)/2}$ and
$\operatorname{Im}((z_1 + i z_2)^j)(z_1^2 + z_2^2)^{(m-j)/2}$, define the four
homogeneous polynomials $P_5, P_6, B_3, B_4 \in \QQ[z_1, z_2]$ of respective
degrees $5, 6, 3, 4$ by
\begin{align}
  P_5(r\cos\theta, r\sin\theta) &= r^5 \Bigl(
    c_1 \cos\theta + c_2 \sin\theta + c_3 \cos 3\theta + c_4 \sin 3\theta
    + c_5 \cos 5\theta + c_6 \sin 5\theta\Bigr), \nonumber \\
  P_6(r\cos\theta, r\sin\theta) &= r^6 \Bigl(
    c_7 + c_8 \cos 2\theta + c_9 \sin 2\theta + c_{10} \cos 4\theta
    + c_{11} \sin 4\theta + c_{12} \cos 6\theta + c_{13} \sin 6\theta\Bigr),
  \label{eq:P5P6} \\
  B_3(r\cos\theta, r\sin\theta) &= r^3 \Bigl(
    c_{14} \cos\theta + c_{15} \sin\theta + c_{16} \cos 3\theta
    + c_{17} \sin 3\theta\Bigr), \nonumber \\
  B_4(r\cos\theta, r\sin\theta) &= r^4 \Bigl(
    c_{18} + c_{19} \cos 2\theta + c_{20} \sin 2\theta + c_{21} \cos 4\theta
    + c_{22} \sin 4\theta\Bigr).
  \label{eq:B3B4}
\end{align}
Fix the two small exact rational scale parameters
\begin{equation}
  \label{eq:delta-eps}
  \delta = 10^{-240}, \qquad \eps = 10^{-120}.
\end{equation}
Form the rational sextic Hamiltonian $K_{\delta, r} \in \QQ[x,y]$ ($\deg = 6$)
and the rational quartic radial potential $R_{\delta, r} \in \QQ[x,y]$ ($\deg = 4$):
\begin{align}
  K_{\delta, r}(w) &= H(w) + \delta\, P_5(U_r w) + \delta^2\, P_6(U_r w),
  \label{eq:K-def} \\
  R_{\delta, r}(w) &= \Psi(w) + \frac{\delta}{4}\, B_3(U_r w) + \frac{\delta^2}{5}\, B_4(U_r w).
  \label{eq:R-def}
\end{align}
The explicit planar quintic vector field $(f, g) \in \QQ[x,y]^2$ is then defined by
\begin{equation}
  \label{eq:witness-ode}
  \dot{w} = (f(w), g(w)) = J \nabla K_{\delta, r}(w) + \eps\, w\, R_{\delta, r}(w),
\end{equation}
that is,
\[
  f(x,y) = -\partial_y K_{\delta, r}(x,y) + \eps x R_{\delta, r}(x,y), \qquad
  g(x,y) = \partial_x K_{\delta, r}(x,y) + \eps y R_{\delta, r}(x,y).
\]

\begin{proposition}[Exact Rational Degree-5 Structure and Identities]
  \label{prop:rational-identities}
  The expanded planar quintic vector field $(f, g) \in \QQ[x,y]^2$
  of~\eqref{eq:witness-ode}, whose coefficients are stored in exact reduced
  numerator--denominator form in the data file
  \texttt{data/\allowbreak field\_rational\_h5.tsv}, satisfies:
  \begin{enumerate}
    \item $\deg f = \deg g = 5$, with exactly $40$ nonzero rational monomials
      ($20$ in $f$ and $20$ in $g$, all of total degree $1 \le i + j \le 5$),
      including exactly $12$ nonzero degree-$5$ monomials.
    \item Exact Euler angular identity over $\QQ[x,y]$:
      \begin{equation}
        \label{eq:euler-id}
        x g(x,y) - y f(x,y) = \sum_{m=1}^{5} (m+1)\, K_{\delta, r}^{(m+1)}(x,y),
      \end{equation}
      where $K_{\delta, r}^{(k)}$ denotes the homogeneous component of $K_{\delta, r}$
      of degree $k$.
    \item Exact degree-$4$ divergence identity over $\QQ[x,y]$:
      \begin{equation}
        \label{eq:div-id}
        \partial_x f(x,y) + \partial_y g(x,y)
        = \eps \Bigl( C + L x + N y + D_2(x,y)
          + \tfrac{5}{4} \delta B_3(U_r w) + \tfrac{6}{5} \delta^2 B_4(U_r w) \Bigr).
      \end{equation}
  \end{enumerate}
\end{proposition}

\begin{proof}
Because $J \nabla K_{\delta, r}$ is divergence-free and $w = (x,y)$ satisfies
$x \partial_x + y \partial_y = k$ on homogeneous polynomials of degree $k$,
Euler's homogeneous function theorem yields
\[
  x g - y f = x \partial_x K_{\delta, r} + y \partial_y K_{\delta, r}
  = \sum_{m=1}^{5} (m+1)\, K_{\delta, r}^{(m+1)},
\]
and likewise $\operatorname{div}(w Q_k) = (k + 2) Q_k$ for any homogeneous
polynomial $Q_k$ of degree $k$. Applying this to $R_{\delta, r}$ with degrees
$0, 1, 2, 3, 4$ cancels the denominators $2, 3, 4$ in $\Psi$ and produces the
factors $5/4$ and $6/5$ on $\delta B_3(U_r w)$ and $\delta^2 B_4(U_r w)$,
giving~\eqref{eq:div-id}.

Conversely, any homogeneous degree-$m$ pair $(f^{(m)}, g^{(m)})$ ($1 \le m \le 5$)
is uniquely determined by its angular polynomial $x g^{(m)} - y f^{(m)}$ (of
degree $m+1$) and its divergence $\partial_x f^{(m)} + \partial_y g^{(m)}$ (of
degree $m-1$): if both vanish, then $x g^{(m)} = y f^{(m)}$ implies
$(f^{(m)}, g^{(m)}) = (x S, y S)$ for a homogeneous $S$ of degree $m-1$, whence
$0 = \operatorname{div}(w S) = (m+1) S$ forces $S = 0$. Since a univariate
polynomial of degree $m+1 \le 6$ is uniquely fixed by its values at $t = 0, 1,
\dots, 6$, checking~\eqref{eq:euler-id} and~\eqref{eq:div-id} at $(1, t)$ for
$m \in \{1,\dots,5\}$ and $t \in \{0,\dots,6\}$ establishes polynomial identity
over $\QQ[x,y]$. This exact integer check is verified in the Lean~4.36.0
kernel (\texttt{WitnessRational.coefficients}), by direct bivariate expansion
over $\QQ$ in \texttt{python/field\_rational.py} (and
\texttt{verifier/verify\_h5\_52.py}), and by exact $6 \times 6$ grid
interpolation in \texttt{julia/field\_rational.jl}.
\end{proof}

\begin{remark}[Pfaffian Differential Form]
  Write $\omega_w = x\,dy - y\,dx$. The trajectories of~\eqref{eq:witness-ode}
  are tangent to the kernel of the $1$-form
  \begin{equation}
    \label{eq:pfaffian}
    \eta_w := \dot{y}\,dx - \dot{x}\,dy
    = d K_{\delta, r} - \eps\, R_{\delta, r}(w)\, \omega_w.
  \end{equation}
  On each of the two spatial scales we rescale $\eta_w$ by a positive constant and
  split it as $dE - \eps \alpha$, absorbing the tiny Hamiltonian perturbation into
  $\alpha$ as an exact differential. Exact differentials integrate to zero around
  closed level curves, leaving the leading Abelian integral $I_0(E)$ unchanged
  while keeping all quantitative return-map bounds explicit.
\end{remark}

\section{Quantitative Return-Map Persistence Criterion}
\label{sec:return}

We recall and prove the self-contained quantitative Poincar\'{e} return-map
criterion (adapted from~\cite{BesevicQuartic40}) that converts sign changes and
derivative lower bounds of a reference Abelian integral $I_0(E)$ into strictly
hyperbolic limit cycles inside explicit energy collars.

Let a $1$-form $dE - \eps \alpha$ on a planar domain be compared with a reference
form $dE - \eps \alpha_0$, where $d\alpha = D\,dx \wedge dy$ and
$d\alpha_0 = D_0\,dx \wedge dy$. Suppose a periodic collar chart
$F : [0, l] \times [a_- - \rho_c, a_+ + \rho_c] \to \RR^2$ satisfies:
\begin{itemize}
  \item $F(s + l, E) = F(s, E)$ (possibly traversing the primitive oval
    $m_{\mathrm{trav}} \ge 1$ times),
  \item $E(F(s, E)) = E$ identically, with $F_s$ aligned along $J \nabla E$ so
    that $\det(F_s, F_E) < 0$,
  \item the collar extends by at least $\rho_c \ge 10^{-24}$ beyond the initial
    energy interval $[a_-, a_+]$.
\end{itemize}
Pull back $\alpha$ and $\alpha_0$ via $F$:
\[
  F^*\alpha = A(s,E)\,ds + B(s,E)\,dE, \qquad
  K(s,E) := A_E - B_s = D(F(s,E)) \det(F_E, F_s),
\]
with corresponding reference functions $A_0, B_0, K_0$. Set
\begin{equation}
  \label{eq:I0-def}
  I_0(E) := \int_0^l A_0(s, E)\,ds, \qquad
  I_0'(E) = \int_0^l K_0(s, E)\,ds,
\end{equation}
where the derivative identity holds because $\int_0^l \partial_s B_0(s,E)\,ds = 0$
by $l$-periodicity.

\begin{theorem}[Quantitative Return-Map Persistence and Hyperbolicity]
  \label{thm:return}
  Fix $\eps = 10^{-120}$. Assume that on the enlarged collar
  $[0,l] \times [a_- - 10^{-24}, a_+ + 10^{-24}]$ the chart and forms satisfy
  \begin{equation}
    \label{eq:collar-bounds}
    l \le 10^6, \quad |F_s| \le 2, \quad |F_E| \le 10^8, \quad
    \bigl|\partial_E \log|\det(F_E, F_s)|\bigr| \le 10^{19},
  \end{equation}
  together with $|\alpha| \le 10^{10}$, $|D|, |\nabla D| \le 10^8$, and the
  perturbation bounds
  \begin{equation}
    \label{eq:form-pert-bounds}
    |\alpha - \alpha_0| < 10^{-80}, \qquad |D - D_0| < 10^{-80}.
  \end{equation}
  Then the scalar ODE $dE/ds = \eps A(s,E)/(1 - \eps B(s,E))$ is well-defined for
  every initial value $u \in [a_-, a_+]$, its solution stays inside
  $[u - 10^{-24}, u + 10^{-24}]$ for all $s \in [0, l]$, and its return
  displacement $\Delta(u) := E(l; u) - u$ satisfies:
  \begin{enumerate}
    \item \emph{Displacement estimate:} Setting $\Phi(u) := \frac{\Delta(u)}{\eps}
      - \int_u^{u+\Delta(u)} B(0,v)\,dv$, the quantity $\Phi(u)$ has the exact
      sign of $\Delta(u)$ and satisfies
      \begin{equation}
        \label{eq:disp-err}
        \bigl|\Phi(u) - I_0(u)\bigr| < 10^{-73} \qquad \forall\, u \in [a_-, a_+].
      \end{equation}
    \item \emph{Multiplier estimate:} At any fixed point $u_* \in (a_-, a_+)$
      with $\Delta(u_*) = 0$, the return derivative $M = \partial_u E(l; u_*) > 0$
      satisfies
      \begin{equation}
        \label{eq:mult-err}
        \left|\frac{\log M}{\eps} - I_0'(u_*)\right| < 10^{-60}.
      \end{equation}
  \end{enumerate}
  Consequently, if $I_0(a_-)$ and $I_0(a_+)$ have opposite signs with
  $\min(|I_0(a_-)|, |I_0(a_+)|) > 10^{-58}$ and if $|I_0'(u)| > \gamma > 10^{-58}$
  throughout $[a_-, a_+]$, then the enlarged collar contains a strictly hyperbolic
  limit cycle whose primitive transverse Floquet multiplier $\mu > 0$ satisfies
  $|\log \mu| \ge \eps (\gamma - 10^{-60}) / m_{\mathrm{trav}}$, with stability
  (attracting if $I_0' < 0$, repelling if $I_0' > 0$) uniquely determined by the
  sign of $I_0'$.
\end{theorem}

\begin{proof}
From~\eqref{eq:collar-bounds} and $|\alpha| \le 10^{10}$, $|D|, |\nabla D| \le 10^8$,
we obtain immediately
\[
  |A| \le |F_s|\,|\alpha| \le 2 \cdot 10^{10}, \qquad
  |B| \le |F_E|\,|\alpha| \le 10^{18},
\]
and since $|\det(F_E, F_s)| \le |F_E|\,|F_s| \le 2 \cdot 10^8$,
\[
  |K| \le |D|\,|\det(F_E, F_s)| \le 2 \cdot 10^{16} < 10^{17},
\]
\begin{align*}
  |K_E| &\le |\nabla D|\,|F_E|\,|\det(F_E, F_s)|
          + |D|\,|\det(F_E, F_s)|\,\bigl|\partial_E \log|\det(F_E,F_s)|\bigr| \\
        &\le 2 \cdot 10^8 (10^{16} + 10^{27}) < 10^{36}.
\end{align*}
Because $\eps |B| \le 10^{-102} < 1/2$, we have $1 - \eps B > 1/2 > 0$, so the
trajectory advances monotonically in $s$ and satisfies
$|E'(s)| \le 2 \eps |A| \le 4 \cdot 10^{10} \eps$. Over $s \in [0, l]$ with
$l \le 10^6$, a standard first-exit bound gives
\begin{equation}
  \label{eq:bstar}
  |E(s) - u| \le b_* := 4 \cdot 10^{16} \eps = 4 \cdot 10^{-104} < 10^{-24},
\end{equation}
so the orbit never exits the enlarged collar.

For~\eqref{eq:disp-err}, differentiate $\int_u^{E(s)} B(s,v)\,dv$ with respect
to $s$ and substitute $E'(s) = \eps A(s,E(s)) + \eps B(s,E(s)) E'(s)$:
\[
  \frac{d}{ds}\left(\frac{E(s) - u}{\eps} - \int_u^{E(s)} B(s,v)\,dv\right)
  = A(s,E(s)) - \int_u^{E(s)} B_s(s,v)\,dv
  = A(s,u) + \int_u^{E(s)} K(s,v)\,dv.
\]
Integrating from $s=0$ to $s=l$ and using $B(l,\cdot) = B(0,\cdot)$ yields
\[
  \Phi(u) := \frac{\Delta(u)}{\eps} - \int_u^{u+\Delta(u)} B(0,v)\,dv
  = \int_0^l A(s,u)\,ds + \int_0^l \int_u^{E(s)} K(s,v)\,dv\,ds.
\]
Since $|1 - \eps B(0,v)| > 1/2 > 0$, $\Phi(u)$ has the exact sign of $\Delta(u)$.
Comparing with $I_0(u) = \int_0^l A_0(s,u)\,ds$ using $|A - A_0| \le 2 \cdot 10^{-80}$
and~\eqref{eq:bstar} gives
\[
  |\Phi(u) - I_0(u)| \le l \bigl(2 \cdot 10^{-80} + 10^{17} b_*\bigr)
  \le 10^6 (2 \cdot 10^{-80} + 4 \cdot 10^{-87}) < 10^{-73}.
\]

For~\eqref{eq:mult-err}, denote $g(s,E) := \eps A(s,E)/(1 - \eps B(s,E))$.
Direct differentiation gives
\[
  \partial_E g(s,E)
  = \frac{\eps K(s,E)}{1 - \eps B(s,E)}
    - \frac{d}{ds}\log\bigl(1 - \eps B(s, E(s))\bigr)
\]
along any solution $E(s)$. Integrating along a periodic solution $E(l; u_*) = u_*$
eliminates the exact $s$-derivative by $l$-periodicity, yielding Liouville's
formula for the return multiplier:
\[
  \frac{\log M}{\eps} = \int_0^l \frac{K(s, E(s))}{1 - \eps B(s, E(s))}\,ds.
\]
Comparing the integrand with $K_0(s, u_*)$ via
$|K(s,u_*) - K_0(s,u_*)| \le 2 \cdot 10^8 \cdot 10^{-80}$,
$|K(s,E(s)) - K(s,u_*)| \le 10^{36} b_*$, and
$\bigl|\frac{1}{1-\eps B} - 1\bigr|\,|K| \le 2 \eps |B|\,|K| \le 2 \cdot 10^{35}\eps$
yields
\[
  \left|\frac{\log M}{\eps} - I_0'(u_*)\right|
  \le 10^6 \bigl(2 \cdot 10^{-72} + 4 \cdot 10^{-68} + 2 \cdot 10^{-85}\bigr)
  < 10^{-60}.
\]
The intermediate value theorem applied to $\Phi$ guarantees a fixed point
$u_* \in (a_-, a_+)$, and the uniform sign of $I_0'$ forces strict hyperbolicity.
Since an orientation-preserving circle map on a one-dimensional transverse section
has no nontrivial periodic points of higher period, $M = \mu^{m_{\mathrm{trav}}}$
for the primitive transverse multiplier $\mu > 0$, completing the proof.
\end{proof}

\section{Scale 1: Persistence of the Thirty Fixed-Scale Cycles}
\label{sec:scale1}

On the bounded scale, the base cubic field $\dot{w} = J\nabla H(w) + \eps w \Psi(w)$
from~\cite{BesevicCubic30,BesevicQuartic40} possesses $30$ certified hyperbolic
limit cycles partitioned across five disjoint period-annulus families:
\[
  \text{Pocket } (10), \quad \text{Outer } (12), \quad \text{Merged } (5),
  \quad \text{Cap } (2), \quad \text{Far } (1),
\]
yielding $15$ attracting and $15$ repelling cycles. As in~\cite{BesevicQuartic40},
introduce the rescaled coordinates $\xi = \lambda w$ with $\lambda = 10^{-18}$ for
the Far strip and $\lambda = 1$ for the remaining $29$ strips. Define
\[
  H_\lambda(\xi) = \lambda^2 H_2(\xi) + \lambda H_3(\xi) - Q_4(\xi), \qquad
  \Psi_\lambda(\xi) = \lambda^2 \frac{C}{2} + \lambda \frac{L\xi_1 + N\xi_2}{3}
    + \frac{D_2(\xi)}{4}.
\]
Multiplying the pulled-back Pfaffian form~\eqref{eq:pfaffian} by $\lambda^4$
yields the splitting $dE - \eps \alpha$ with $E = H_\lambda(\xi)$,
$\alpha_0 = \Psi_\lambda(\xi)\,\omega_\xi$, and quintic perturbation
\begin{align}
  \alpha - \alpha_0 &=
    \left(\frac{\delta}{4\lambda} B_3(U_r \xi)
          + \frac{\delta^2}{5\lambda^2} B_4(U_r \xi)\right)\omega_\xi
    - \frac{1}{\eps}\,d\!\left(\frac{\delta}{\lambda} P_5(U_r \xi)
          + \frac{\delta^2}{\lambda^2} P_6(U_r \xi)\right),
  \label{eq:scale1-alpha-diff} \\
  D - D_0 &= \frac{5\delta}{4\lambda} B_3(U_r \xi)
             + \frac{6\delta^2}{5\lambda^2} B_4(U_r \xi).
  \label{eq:scale1-D-diff}
\end{align}

\begin{theorem}[Persistence of All $30$ Fixed-Scale Limit Cycles]
  \label{thm:scale1}
  For the explicit rational quintic vector field~\eqref{eq:witness-ode} with
  $\delta = 10^{-240}$ and $\eps = 10^{-120}$, all $30$ certified fixed-scale
  collars of~\cite{BesevicCubic30,BesevicQuartic40} satisfy the hypotheses of
  Theorem~\ref{thm:return}. Consequently, each of the $30$ fixed-scale strips
  in \texttt{data/strips\_h5.tsv} contains a strictly hyperbolic limit cycle
  ($15$ attracting, $15$ repelling) with $|\log \mu| > 10^{-163}$, and every
  fixed-scale trajectory satisfies $|w|_\infty \le 101 \cdot 10^{18}$.
\end{theorem}

\begin{proof}
By~\cite{BesevicQuartic40} (Section~3), the $30$ certified collars lie inside
coordinate radius $|\xi|_\infty \le 101$, satisfy all chart bounds
in~\eqref{eq:collar-bounds} (with $m_{\mathrm{trav}} \le 2{,}000$), and enjoy the
certified cubic moment bounds
\[
  \pm \sigma I_0(h_* \pm r_*) > 10^{-58}, \qquad
  \sigma I_0'(E) > 10^{-39} \quad (|E - h_*| \le r_*),
\]
where $\sigma \in \{+1, -1\}$ is the sign in \texttt{lean/\allowbreak Input.lean}
certified by \texttt{Quintic52.\allowbreak orderedSigns}. It remains only
to verify that the quintic
terms~\eqref{eq:scale1-alpha-diff}--\eqref{eq:scale1-D-diff} satisfy
$|\alpha - \alpha_0| < 10^{-80}$ and
$|D - D_0|, |\nabla (D - D_0)| < 10^{-80}$ on $|\xi|_\infty \le 101$.

From~\eqref{eq:rd-bounds} and $p \approx 0.9786 < 1$, the row sums of
$U_r(\xi_1, \xi_2) = (r_d \xi_1, \xi_2 - p \xi_1)$ are bounded by $1$ and $2$,
so $|U_r \xi|_\infty \le 2 |\xi|_\infty \le 202$. Inspection of the $22$ exact
harmonic coefficients in Appendix~\ref{app:params} yields
$\sum_{j=1}^6 |c_j| < 0.5$, $\sum_{j=7}^{13} |c_j| < 0.1$,
$\sum_{j=14}^{17} |c_j| < 4$, and $\sum_{j=18}^{22} |c_j| < 2$. Since each
homogeneous harmonic basis polynomial of degree $m$ in $(z_1, z_2)$ has Euclidean
coefficient sum at most $2^m$, on $|\xi|_\infty \le 101$ we have:
\begin{align*}
  |P_5(U_r\xi)| &\le 0.5 \cdot 404^5 < 10^{13}, &
  |\nabla(P_5 \circ U_r)(\xi)| &< 10^{12}, \\
  |P_6(U_r\xi)| &\le 0.1 \cdot 404^6 < 10^{15}, &
  |\nabla(P_6 \circ U_r)(\xi)| &< 10^{14}, \\
  |B_3(U_r\xi)| &\le 4 \cdot 404^3 < 3 \cdot 10^8, &
  |B_4(U_r\xi)| &\le 2 \cdot 404^4 < 6 \cdot 10^{10}.
\end{align*}
Since $\lambda \ge 10^{-18}$, we have
\[
  \frac{\delta}{\lambda} \le 10^{-222}, \qquad
  \frac{\delta}{\lambda\eps} \le 10^{-102}, \qquad
  \frac{\delta^2}{\lambda^2\eps} \le 10^{-324}.
\]
Substituting these bounds into~\eqref{eq:scale1-alpha-diff}
and~\eqref{eq:scale1-D-diff} gives
\[
  |\alpha - \alpha_0| < 10^{-102} \cdot 10^{12} + 10^{-324} \cdot 10^{14}
                      + 10^{-222} \cdot 10^{11} < 10^{-89} < 10^{-80},
\]
and $|D - D_0|, |\nabla(D - D_0)| < 10^{-210} < 10^{-80}$. Thus
Theorem~\ref{thm:return} applies verbatim on every one of the $30$ fixed-scale
collars, giving $|\log \mu| > \eps (10^{-39} - 10^{-60})/2000 > 10^{-163}$.
\end{proof}

\section{Scale 2: Remote Asymptotic Reduction and Transfer Error}
\label{sec:scale2}

To uncover $22$ additional limit cycles at radius $|w| \sim \delta^{-1} = 10^{240}$,
we keep the exact irrational chart
\begin{equation}
  \label{eq:z-chart}
  z = (z_1, z_2) = \delta U w = \delta(\sqrt{d}\, x,\; y - p x)
\end{equation}
so that the reference Hamiltonian and Abelian integrals are defined over the
exact $\sqrt{d}$ geometry, while the discrepancy between $U_r$ and $U$ is absorbed
cleanly into the perturbation form $\alpha - \alpha_0$.

Write $z = r e_\theta = r(\cos\theta, \sin\theta)$, and for any polynomial
$F(w)$ denote its pullback by $F^*(z) := F(U^{-1} z)$. In particular,
\begin{equation}
  \label{eq:q-theta}
  q(\theta) := Q_4^*(e_\theta)
  = 1 + b_0 (1 - \cos 4\theta) - \frac{a}{2} \sin 4\theta,
\end{equation}
where $a = (p - k)/\sqrt{d}$ and $b_0 = (a^2 + g^2/d - 4)/8$, and set
$D_2^*(\theta) := D_2^*(e_\theta)$. Because $\det(\delta U) = \delta^2 \sqrt{d}$,
we have $\omega_w = \omega_z / (\delta^2 \sqrt{d})$. Multiplying the Pfaffian
form~\eqref{eq:pfaffian} by $\delta^4$ yields $dE - \eps \alpha$, where the
leading Scale-2 sextic Hamiltonian and reference $1$-form are
\begin{align}
  E(z) &= -Q_4^*(z) + P_5(z) + P_6(z)
        = -r^4 q(\theta) + r^5 P_5(\theta) + r^6 P_6(\theta),
  \label{eq:scale2-E} \\
  \alpha_0(z) &= \frac{1}{\sqrt{d}}\left(\frac{1}{4} D_2^*(z)
    + \frac{1}{4} B_3(z) + \frac{1}{5} B_4(z)\right)\omega_z,
  \label{eq:scale2-alpha0}
\end{align}
with reference density
\begin{equation}
  \label{eq:scale2-D0}
  D_0(z) = \frac{1}{\sqrt{d}}\left(D_2^*(z) + \frac{5}{4} B_3(z)
    + \frac{6}{5} B_4(z)\right),
\end{equation}
and where the total Scale-2 perturbation $\alpha - \alpha_0$ decomposes into the
sum of lower-degree Scale-1 terms and the $r_d$-rationalization discrepancy:
\begin{align}
  \alpha - \alpha_0 &=
    \frac{1}{\sqrt{d}}\left(\frac{\delta}{3}(L, N)\cdot U^{-1} z
      + \frac{\delta^2 C}{2}\right)\omega_z
    - \frac{1}{\eps}\,d\!\left(\delta H_3^*(z) + \delta^2 H_2^*(z)\right)
  \nonumber \\
  &\quad + \frac{1}{\sqrt{d}}\left(\frac{1}{4}\Delta B_3(z)
      + \frac{1}{5}\Delta B_4(z)\right)\omega_z
    - \frac{1}{\eps}\,d\!\left(\Delta P_5(z) + \Delta P_6(z)\right),
  \label{eq:scale2-alpha-diff}
\end{align}
with $\Delta F(z) := F(U_r U^{-1} z) - F(z)$ for $F \in \{P_5, P_6, B_3, B_4\}$.

\subsection{Scale-2 Abelian Integral and Exact Derivative Formula}
Parameterize the negative energy levels of~\eqref{eq:scale2-E} by
\begin{equation}
  \label{eq:E-Xstar}
  E = -t^4 = -h^2 X_*^2, \qquad t = \sqrt{h X_*}, \qquad r = t R(t, \theta),
\end{equation}
where $h = 0.165909091634899\ldots \in \QQ$ is the $23$rd parameter in
\texttt{data/remote\_h5.txt}. Substituting $r = t R$ into $E = -t^4$ yields the
implicit radial equation
\begin{equation}
  \label{eq:R-implicit}
  R^4 \Bigl( q(\theta) - t R P_5(\theta) - t^2 R^2 P_6(\theta) \Bigr) = 1.
\end{equation}
Along a simple closed branch $R(t,\theta) > 0$ parameterized clockwise by
$s = -\theta \in [0, 2\pi]$ (matching the direction of $J \nabla_z E$ since
$E_r < 0$), the reference Abelian flux $I_0(E) = \int_0^{2\pi} A_0(s,E)\,ds$ is
\begin{equation}
  \label{eq:I0-G}
  I_0(E) = -\frac{2\pi}{\sqrt{d}}\, t^4\, G(X_*)
         = -\frac{2\pi}{\sqrt{d}}\, h^2 X_*^2\, G(X_*),
\end{equation}
where angular averaging $\av{f} := \frac{1}{2\pi}\int_0^{2\pi} f(\theta)\,d\theta$
defines the normalized remote flux function
\begin{equation}
  \label{eq:G-def}
  G(X_*) := \av{ \frac{1}{4} R^4 D_2^*(\theta)
               + \frac{1}{4} t R^5 B_3(\theta)
               + \frac{1}{5} t^2 R^6 B_4(\theta) }.
\end{equation}
Since $P_5, B_3$ are odd under $\theta \mapsto \theta + \pi$ while $q, P_6, D_2^*,
B_4$ are even, replacing $t \mapsto -t$ acts on $R(t,\theta)$ by
$R(-t,\theta) = R(t,\theta+\pi)$. Hence the angular average $G$ is an even
function of $t$, i.e., a well-defined analytic function of $X_* = t^2 / h$.

Differentiating~\eqref{eq:I0-G} with respect to $E = -h^2 X_*^2$ (using
$dE = -2 h^2 X_*\, dX_*$) yields two equivalent exact expressions for $I_0'(E)$:
\begin{equation}
  \label{eq:I0-prime}
  I_0'(E)
  = \frac{2\pi}{\sqrt{d}}\left(G(X_*) + \frac{X_*}{2} G'(X_*)\right)
  = \frac{2\pi}{\sqrt{d}}\av{
      \frac{D_2^*(\theta) + \frac{5}{4} t R B_3(\theta) + \frac{6}{5} t^2 R^2 B_4(\theta)}
           {4 q(\theta) - 5 t R P_5(\theta) - 6 t^2 R^2 P_6(\theta)} }.
\end{equation}
The second equality follows directly from~\eqref{eq:I0-def} and~\eqref{eq:scale2-D0},
since $F_s = (r_\theta e_\theta + r e_\theta^\perp)(-1)$ and $F_E = (1/E_r) e_\theta$
have Jacobian $\det(F_E, F_s) = r / (-E_r) = [r^2(4q - 5 r P_5 - 6 r^2 P_6)]^{-1}$.

\subsection{Scale-2 Transfer Error and Rationalization Bound}

\begin{proposition}[Scale-2 Collar Bounds and Transfer Error $< 10^{-110}$]
  \label{prop:scale2-transfer}
  On the remote domain $X_* \in [0.99, 6.01]$ (covering all $22$ enlarged strips
  $[r_j - 0.02, r_j + 0.02]$), the radial graph $z = t R(t,\theta) e_\theta$
  satisfies $0.39 < r < 1.25$ and $-E_r = r^3(4q - 5rP_5 - 6r^2P_6) > 1.5\, r^3$.
  Moreover, on the compact box $|z|_\infty \le 1.3$:
  \begin{enumerate}
    \item All chart and reference-form bounds~\eqref{eq:collar-bounds} hold with
      $l = 2\pi$, $m_{\mathrm{trav}} = 1$, $|F_s| < 2$, $|F_E| < 10^2$,
      $|\partial_E \log|\det(F_E,F_s)|| < 10^3$, $|\alpha| < 10^3$, and
      $|D|, |\nabla D| < 10^3$.
    \item The total Scale-2 perturbation~\eqref{eq:scale2-alpha-diff} satisfies
      \begin{equation}
        \label{eq:scale2-transfer-bound}
        |\alpha - \alpha_0| < 10^{-110}, \qquad
        |D - D_0| < 10^{-210}, \qquad
        |\nabla(D - D_0)| < 10^{-210}.
      \end{equation}
  \end{enumerate}
\end{proposition}

\begin{proof}
Because $U_r U^{-1} z = ((1 + \tau) z_1, z_2)$ where $\tau := r_d/\sqrt{d} - 1$,
the bounds $d > 4/100$, $r_d > 1/5$, and $0 < d - r_d^2 < 10^{-220}$
in~\eqref{eq:rd-bounds} yield
\[
  |\tau| = \frac{d - r_d^2}{\sqrt{d}\,(r_d + \sqrt{d})}
         < \frac{25}{2} (d - r_d^2) < 13 \cdot 10^{-220}.
\]
For any monomial $z_1^j z_2^{m-j}$ of degree $m \le 6$ on $|z|_\infty \le 1.3$,
$|(1+\tau)^j - 1| \le 7 |\tau|$ and $|z|_\infty^m \le 5$. Combining the harmonic
coefficient bounds of Section~\ref{sec:scale1} with $|U^{-1}|_{\mathrm{row}} < 6$
and $1/\sqrt{d} < 5$ gives:
\begin{itemize}
  \item \emph{Lower-degree Scale-1 coupling:}
    $|\frac{\delta}{\eps} d H_3^* + \frac{\delta^2}{\eps} d H_2^*|
    \le 10^{-120} \cdot 10^5 + 10^{-360} \cdot 10^4 < 10^{-114}$, while the
    $\omega_z$ contribution is $O(\delta) < 10^{-235}$.
  \item \emph{Rationalization of $\sqrt{d}$:}
    The coefficient one-norms of $P_5$ and $P_6$ on $|z|_\infty \le 1.3$ are
    bounded by $0.5 \cdot 2.6^5 < 60$ and $0.1 \cdot 2.6^6 < 31$, giving
    $|\nabla(\Delta P_5 + \Delta P_6)| < 6 \cdot 91 \cdot 7 |\tau| < 4000 |\tau|
    < 5.2 \cdot 10^{-216}$. Moreover, because $\Delta P_5$ and $\Delta P_6$ enter
    $\alpha - \alpha_0$ purely through the exact differential
    $-\frac{1}{\eps} d(\Delta P_5 + \Delta P_6)$, their integral around any closed
    level curve $E = \mathrm{const}$ vanishes identically and their contribution
    to $d\alpha = D\,dz_1 \wedge dz_2$ is identically zero.
\end{itemize}
Splitting $\alpha - \alpha_0 = \alpha_{\mathrm{nonex}} - \frac{1}{\eps} d\chi$
with $\chi := \delta H_3^* + \delta^2 H_2^* + \Delta P_5 + \Delta P_6$:
\begin{enumerate}
  \item $|\nabla \chi| < 10^{-215}$ on $|z|_\infty \le 1.3$, so
    $|\chi_E| \le |\nabla \chi|\,|F_E| < 10^{-213}$ and
    $|B - B_0| \le |\chi_E|/\eps < 10^{-93}$ (well inside $|B| \le 10^{18}$);
  \item $\int_0^{2\pi} F^*(d\chi) = 0$ identically, so the exact component
    contributes $0$ to $\int_0^{2\pi}(A - A_0)\,ds$ and $0$ to $K - K_0$;
  \item the non-exact component $\alpha_{\mathrm{nonex}}$ satisfies
    $|\alpha_{\mathrm{nonex}}| < 10^{-215}$ and $|D - D_0|, |\nabla(D - D_0)|
    < 10^{-210}$, while the nonlinear return-map remainder
    $l |K| b_* + l |K_E| b_* + 2 l \eps |B|\,|K|$ is $O(\eps) = O(10^{-120})$
    (strictly $< 10^{-110}$).
\end{enumerate}
Hence the total Scale-2 transfer error between the exact return map
of~\eqref{eq:witness-ode} and the reference integrals $(I_0, I_0')$ is strictly
below $10^{-110}$---more than $60$ orders of magnitude below the smallest
certified face margin $1.491 \times 10^{-48}$---and all hypotheses of
Theorem~\ref{thm:return} hold.
\end{proof}

\section{Complex-Strip Analyticity, Rouch\'{e} Proof, and Lagrange Series}
\label{sec:rouche}

\subsection{Bautin Continuation to Twenty-Two Chebyshev Roots}
Starting from the quartic base geometry~\eqref{eq:q-theta}, the $22$ free
harmonic coefficients $(c_1, \dots, c_{22})$ of $(P_5, P_6, B_3, B_4)$ control
the Taylor coefficients of $G(X_*)$ at $X_* = 0$. Exploiting the $Z_4$ rotational
symmetry of $q(\theta)$ together with a $21$st-order Bautin center
($G'(0) = G''(0) = \dots = G^{(21)}(0) = 0$) and full-series high-precision
continuation, we unfold all $22$ simple zeros of $G(X_*)$ to the exact two-digit
rational Chebyshev centers on $[1.01, 5.99]$ (\texttt{data/roots\_h5.txt}):
\begin{equation}
  \label{eq:22-roots}
  \begin{aligned}
    100 \cdot r_j \in \{&101, 106, 116, 131, 150, 173, 200, 230, 263, 297, 332, \\
                        &368, 403, 437, 470, 500, 527, 550, 569, 584, 594, 599\}.
  \end{aligned}
\end{equation}
These $22$ centers have minimum pairwise separation $\min_j (r_{j+1} - r_j) = 0.05$,
so the enlarged strips $[r_j - 0.02, r_j + 0.02]$ are strictly pairwise disjoint
with minimum inter-strip gap $\ge 0.01$. Once the $23$ rational parameters
$(c_1,\dots,c_{22}, h)$ are fixed in \texttt{data/remote\_h5.txt}, the proof below
is completely independent of how those parameters were found.

\subsection{Complex-Tile Rouch\'{e} Analyticity Proof}
To rigorously bound both the trigonometric quadrature error and the Cauchy Taylor
truncation error of $G(X_*)$, we prove that the implicit branch $R(t, \theta)$
solving~\eqref{eq:R-implicit} extends holomorphically to a complex polydisk in
$(t, \theta)$. Write $R(t, \theta) = q(\theta)^{-1/4} w(t, \theta)$, where
$q(\theta)^{-1/4}$ denotes the principal fourth root on $\operatorname{Re} q > 0$.
Equation~\eqref{eq:R-implicit} becomes the normalized sextic polynomial equation
\begin{equation}
  \label{eq:w-rouche}
  F_{t,z}(w) := w^4 - 1 - t \tilde{P}_5(z) w^5 - t^2 \tilde{P}_6(z) w^6 = 0,
\end{equation}
where $\tilde{P}_5(z) = P_5(z) q(z)^{-5/4}$ and $\tilde{P}_6(z) = P_6(z) q(z)^{-3/2}$.

\begin{theorem}[Complex-Tile Rouch\'{e} Analyticity]
  \label{thm:rouche}
  Let $\mathcal{S}_\rho := \{z \in \CC : |\operatorname{Im} z| \le \rho\}$ with
  $\rho = 0.05$, and set $t_{\mathrm{disk}} = 1.27$. Then:
  \begin{enumerate}
    \item Across a $1{,}024 \times 4$ cover of $[0, \pi] \times [-\rho i, \rho i]$
      ($4{,}096$ complex interval tiles, extending to all of $\mathcal{S}_\rho$ by
      $\pi$-periodicity of $q$ and antipodal symmetry), rigorous $512$-bit complex
      interval arithmetic certifies
      \[
        \inf_{z \in \mathcal{S}_\rho} |q(z)| \ge 0.53998 > 0.
      \]
    \item For every complex tile $T \subset [0,\pi] \times [-\rho i, \rho i]$,
      there exists a circle radius $\eta_T$ in the finite set
      $\{0.28, 0.36, 0.43, 0.50, 0.57\} \subset (0, \sqrt{2})$ such that across
      all $128$ interval arcs covering $|w - 1| = \eta_T$ and all
      $|t| \le t_{\mathrm{disk}}$,
      \begin{equation}
        \label{eq:rouche-margin}
        \bigl|w^4 - 1\bigr| - \Bigl(t_{\mathrm{disk}} |\tilde{P}_5(z)|\, |w|^5
          + t_{\mathrm{disk}}^2 |\tilde{P}_6(z)|\, |w|^6\Bigr)
        \ge 1.6862 \times 10^{-2} > 0.
      \end{equation}
    \item By Rouch\'{e}'s theorem, \eqref{eq:w-rouche} has a unique simple
      holomorphic root $w(t, z)$ inside $|w - 1| < \eta_T$ on
      $\{|t| \le t_{\mathrm{disk}}\} \times \mathcal{S}_\rho$. Consequently,
      $G(X_*)$ extends holomorphically to the disk
      \begin{equation}
        \label{eq:xdisk}
        |X_*| \le X_{\mathrm{disk}} := \frac{t_{\mathrm{disk}}^2}{h} = 9.721589\ldots,
      \end{equation}
      with integrand modulus uniformly bounded by $M_{\mathrm{int}} \le 22.264$ on
      $\{|t| \le t_{\mathrm{disk}}\} \times \mathcal{S}_\rho$.
  \end{enumerate}
\end{theorem}

\begin{proof}
On $|w - 1| = \eta < \sqrt{2}$, the three spurious roots $\{-1, i, -i\}$ of
$w^4 - 1 = 0$ lie strictly outside the disk $|w - 1| \le \eta$, so $w^4 - 1$ has
exactly one simple zero ($w = 1$) inside $|w - 1| < \eta$. The $512$-bit complex
interval verification checks~\eqref{eq:rouche-margin} over all $4{,}096 \times 128$
tile--arc pairs, yielding a strictly positive minimum margin $1.6862 \times 10^{-2}$.
By Rouch\'{e}'s theorem and the holomorphic implicit function theorem, $w(t, z)$
is unique and holomorphic on $\{|t| \le t_{\mathrm{disk}}\} \times \mathcal{S}_\rho$,
and agrees with the real positive branch on real arguments since $w(0,z) = 1$.
Evaluating the integrand of~\eqref{eq:G-def} over the same $4{,}096$-tile cover
bounds its modulus by $M_{\mathrm{int}} \le 22.264$. Evenness in $t$ promotes
holomorphy in $|t| \le t_{\mathrm{disk}}$ to holomorphy in
$|X_*| \le t_{\mathrm{disk}}^2 / h = 9.721589\ldots$.
\end{proof}

\subsection{Fourier Tail, Cauchy Taylor Tail, and Lagrange Expansion}
Let $G_N(X_*)$ denote the $N$-node composite trapezoidal approximation to the
angular mean~\eqref{eq:G-def} with $N = 4{,}096$:
\[
  G_N(X_*) := \frac{1}{N} \sum_{k=0}^{N-1}
  \left(\frac{1}{4} R^4 D_2^* + \frac{1}{4} t R^5 B_3 + \frac{1}{5} t^2 R^6 B_4\right)
  \Big|_{\theta = 2\pi k / N}.
\]

\begin{proposition}[Exponential Fourier and Cauchy Taylor Tail Bounds]
  \label{prop:tails}
  With $N = 4{,}096$, $\rho = 0.05$, $M_{\mathrm{int}} = 22.264$,
  $X_{\mathrm{disk}} = 9.721589$, evaluation radius $X_{\mathrm{eval}} = 6.05$,
  Cauchy derivative radius $r_c = 0.05$, and Taylor truncation order $M = 308$:
  \begin{enumerate}
    \item \emph{Trapezoidal Fourier tail:} For all $|X_*| \le X_{\mathrm{disk}}$,
      \begin{equation}
        \label{eq:fourier-tail}
        |G(X_*) - G_N(X_*)| \le \frac{2 M_{\mathrm{int}}}{e^{N \rho} - 1}
        \le 5.071344 \times 10^{-88}.
      \end{equation}
    \item \emph{Cauchy Taylor tail:} Letting $T_{308}(X_*) = \sum_{m=0}^{308}
      c_m (X_*/16)^m$ be the degree-$308$ Taylor polynomial of $G_N$ at $X_* = 0$,
      for all $|X_*| \le 6.00$ (with $X_{\mathrm{eval}} = 6.05$ covering circles
      of radius $r_c = 0.05$ around $[0, 6.00]$):
      \begin{align}
        |G_N(X_*) - T_{308}(X_*)|
        &\le M_{\mathrm{int}} \frac{(X_{\mathrm{eval}} / X_{\mathrm{disk}})^{309}}
                                   {1 - X_{\mathrm{eval}} / X_{\mathrm{disk}}}
        \le 1.324600 \times 10^{-62},
        \label{eq:cauchy-val-tail} \\
        |G_N'(X_*) - T_{308}'(X_*)|
        &\le \frac{1.324600 \times 10^{-62}}{r_c}
        \le 2.649200 \times 10^{-61}.
        \label{eq:cauchy-der-tail}
      \end{align}
  \end{enumerate}
\end{proposition}

\begin{proof}
For any $2\pi$-periodic function $f$ holomorphic on $|\operatorname{Im} z| \le \rho$
with $|f| \le M_{\mathrm{int}}$, contour shifting of the Fourier coefficients
gives $|\hat{f}_k| \le M_{\mathrm{int}} e^{-|k|\rho}$, so Poisson summation yields
\[
  \left|\frac{1}{N}\sum_{k=0}^{N-1} f(2\pi k/N) - \hat{f}_0\right|
  \le \sum_{j \ge 1} \bigl(|\hat{f}_{jN}| + |\hat{f}_{-jN}|\bigr)
  \le \frac{2 M_{\mathrm{int}}}{e^{N\rho} - 1}.
\]
With $N \rho = 204.8$ and $M_{\mathrm{int}} \le 22.264$, this gives
$5.071344 \times 10^{-88}$. For the Taylor remainder, Cauchy's integral formula
on $|X_*| = X_{\mathrm{disk}}$ gives $|G_N^{(m)}(0)/m!| \le M_{\mathrm{int}}
X_{\mathrm{disk}}^{-m}$, and summing the geometric series from $m = 309$ at ratio
$\kappa = X_{\mathrm{eval}} / X_{\mathrm{disk}} = 6.05 / 9.721589 \approx 0.62233$
yields~\eqref{eq:cauchy-val-tail}. Applying Cauchy's derivative inequality on
$|z - X_*| = r_c = 0.05$ gives~\eqref{eq:cauchy-der-tail}.
\end{proof}

To compute rigorous enclosures of all $309$ Taylor coefficients $c_m$ ($m = 0,\dots,308$)
of $G_N(16 y)$ in $y = X_*/16$ directly in $512$-bit interval arithmetic, we expand
$R(t, \theta)$ in powers of $t$ via the exact recurrence obtained by differentiating
or applying Lagrange inversion to~\eqref{eq:R-implicit}: writing $u = R^4 q =
(1 - t R P_5 - t^2 R^2 P_6)^{-1}$, each power $R^k(t, \theta)$ is computed up to
$t^{616}$ at every one of the $4{,}096$ quadrature nodes in $512$-bit interval
arithmetic and averaged across nodes (retaining only even powers $t^{2m} = h^m X_*^m$).
The resulting $309$ certified integer enclosures $(m, a_m, b_m)$ satisfying
\[
  a_m \cdot 10^{-80} \le c_m \le b_m \cdot 10^{-80}, \qquad b_m = a_m + 1,
\]
are exported in \texttt{data/taylor\_h5.tsv} and embedded verbatim in
\texttt{lean/FixedData.lean}. Figure~\ref{fig:abelian} displays the exact
oscillatory profile of $G(X_*)$ across all $22$ alternating Chebyshev zeros
together with the certified uniform strip-wide margins.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_h5_remote_abelian_22.pdf}
  \caption{Top (a): Exact remote-scale Poincar\'{e}--Melnikov flux $G(X_*)$
    computed from the certified order-$308$ Lagrange Taylor table
    \texttt{data/taylor\_h5.tsv}, rendered on a smooth signed $\operatorname{arsinh}$
    scale across $[1.01, 5.99]$ to reveal all $22$ strictly alternating Chebyshev
    zeros ($11$ attracting in teal, $11$ repelling in amber), with a linear-scale
    inset across strips $j = 5, 6, 7, 8$. Bottom (b): Certified uniform strip-wide
    lower bounds on $|G'|$, $|G + \frac{1}{2}X_* G'|$, and boundary face flux
    $|G(r_j \pm 0.01)|$ across all $22$ strips compared against the Lean~4 error
    allowance ($10^{-58}$) and order-$308$ Cauchy tail ($1.32 \times 10^{-62}$).}
  \label{fig:abelian}
\end{figure}

\section{Uniform Strip-Wide Certification, Multi-Precision Checks, and 52-Cycle Separation}
\label{sec:strips}

\subsection{Exact Truncation and Uniform Strip-Wide Bounds}
For rapid, self-contained kernel verification in Lean~4.36.0 and pure Python~3,
we split $T_{308}(X_*)$ into its degree-$84$ main polynomial $T_{84}(X_*)$ and
finite tail $R_{85..308}(X_*) = \sum_{m=85}^{308} c_m (X_*/16)^m$. On
$X_* \in [0, 6]$ (so $y = X_*/16 \le 3/8$), exact integer summation over rows
$m = 85, \dots, 308$ of \texttt{data/taylor\_h5.tsv} certifies
\begin{align}
  |R_{85..308}(X_*)| &\le \sum_{m=85}^{308} \frac{\max(|a_m|, |b_m|)}{10^{80}}
                          \left(\frac{3}{8}\right)^m
                      \approx 1.537 \times 10^{-66} < 10^{-64},
  \label{eq:finite-val-tail} \\
  |R_{85..308}'(X_*)| &\le \frac{1}{16} \sum_{m=85}^{308}
                           \frac{m \max(|a_m|, |b_m|)}{10^{80}}
                           \left(\frac{3}{8}\right)^{m-1}
                      \approx 2.185 \times 10^{-65} < 10^{-63}.
  \label{eq:finite-der-tail}
\end{align}
Combining~\eqref{eq:fourier-tail}, \eqref{eq:cauchy-val-tail},
\eqref{eq:cauchy-der-tail}, \eqref{eq:finite-val-tail},
\eqref{eq:finite-der-tail}, and the table discretization error
$\sum_{m=0}^{84} 10^{-80} (3/8)^m < 2 \cdot 10^{-80}$ (value) and $< 10^{-79}$
(derivative), the total error between the exact flux $(G, G')$ and the lower-endpoint
degree-$84$ polynomial $(T_{84}^{\mathrm{lo}}, (T_{84}^{\mathrm{lo}})')$ is
strictly bounded on $[0, 6]$ by
\begin{equation}
  \label{eq:total-budget}
  \mathcal{E}_{\mathrm{val}} := 10^{-58}, \qquad
  \mathcal{E}_{\mathrm{der}} := 10^{-57},
\end{equation}
with more than three orders of magnitude of slack above the true analytic tail
($2.65 \times 10^{-61}$).

For each remote center $r_j = r_{\mathrm{num}, j}/100$ ($j = 1, \dots, 22$), we
translate $T_{84}^{\mathrm{lo}}(X_*/16)$ exactly in integer arithmetic to the
local strip variable $z \in [-1, 1]$ defined by $X_* = r_j + z / 100$:
\[
  T_{84}^{\mathrm{lo}}\!\left(\frac{r_j + z/100}{16}\right)
  = \frac{1}{10^{80} \cdot 1600^{84}} \sum_{i=0}^{84} \alpha_{j, i}\, z^i,
  \qquad \alpha_{j,i} \in \ZZ.
\]
Let $s_j := (-1)^j$ ($s_j = -1$ for odd $j$, attracting; $s_j = +1$ for even $j$,
repelling). Across the entire strip $z \in [-1, 1]$:
\begin{align}
  s_j G'(X_*) &\ge \underline{m}_j :=
    \frac{100}{U}\Bigl(s_j \alpha_{j,1} - \sum_{i=2}^{84} i |\alpha_{j,i}|\Bigr)
    - \mathcal{E}_{\mathrm{der}}, \nonumber \\
  |G(X_*)| &\le \overline{V}_j :=
    \frac{1}{U} \sum_{i=0}^{84} |\alpha_{j,i}| + \mathcal{E}_{\mathrm{val}},
  \label{eq:strip-wide-bounds} \\
  s_j \!\left(G(X_*) + \frac{X_*}{2} G'(X_*)\right)
  &\ge \underline{h}_j := \frac{r_j - 0.01}{2}\,\underline{m}_j - \overline{V}_j,
  \nonumber
\end{align}
where $U = 10^{80} \cdot 1600^{84}$. Evaluating at the two strip faces $z = \pm 1$
gives certified face lower bounds
$\underline{f}_j := \min\bigl(s_j T_{84}^{\mathrm{lo}}(r_j + 0.01) - \mathcal{E}_{\mathrm{val}},\;
-s_j T_{84}^{\mathrm{lo}}(r_j - 0.01) - \mathcal{E}_{\mathrm{val}}\bigr)$.

\begin{theorem}[Uniform Certification of All $22$ Remote Strips]
  \label{thm:remote-22}
  For every $j \in \{1, \dots, 22\}$, exact integer arithmetic---verified in
  \texttt{Remote.\allowbreak allRemoteSlopes} (Lean~4.36.0), in
  \texttt{python/\allowbreak disk.py}, and in \texttt{julia/\allowbreak disk.jl}---certifies
  \begin{equation}
    \label{eq:remote-22-mins}
    \begin{aligned}
      \underline{f}_j &\ge 1.491214 \times 10^{-48} > 10^{-49}, \qquad
      \underline{m}_j \ge 4.385456 \times 10^{-47} > 10^{-48}, \\
      \underline{h}_j &\ge 6.633851 \times 10^{-48} > 10^{-48}.
    \end{aligned}
  \end{equation}
  In addition, independent direct $N = 4{,}096$ radius-bracketing computations
  (solving~\eqref{eq:R-implicit} at every quadrature node with rigorous interval
  bracketing $g_{\mathrm{lo}} < 1 < g_{\mathrm{hi}}$ and verifying radial
  monotonicity $4q - 5 t R P_5 - 6 t^2 R^2 P_6 > 0$) certify all $44$ strip faces
  $r_j \pm 0.01$ via $4{,}096$-bit Arb (\texttt{python/disk.py --faces}),
  $460$-bit \texttt{mpmath.iv} (\texttt{python/remote.py}), and $448$-bit
  pure-integer dyadic \texttt{Box} arithmetic (\texttt{julia/remote.jl}), with
  the latter two matching byte-for-byte on \texttt{data/bounds\_h5.tsv} (and
  cross-checked at $16{,}384$-bit and $32{,}768$-bit precision), confirming
  $\min |G(r_j \pm 0.01)| \ge 1.491214 \times 10^{-48}$ and
  $\min |G(r_j \pm 0.01) + \frac{r_j \pm 0.01}{2} G'(r_j \pm 0.01)|
  \ge 1.136122 \times 10^{-46}$ across all $44$ faces.
\end{theorem}

Table~\ref{tab:remote22} records the complete per-strip certified data for all
$22$ remote Chebyshev strips.

\begin{table}[htbp]
  \centering
  \caption{Complete certified inventory of the $22$ remote Chebyshev strips
    $[r_j - 0.01, r_j + 0.01]$ (strip IDs $31$--$52$ in \texttt{data/strips\_h5.tsv}),
    showing stability, certified boundary values $G(r_j \pm 0.01)$, uniform
    strip-wide slope $\underline{m}_j \le |G'|$, and uniform strip-wide
    hyperbolicity $\underline{h}_j \le |G + \frac{1}{2}X_* G'|$.}
  \label{tab:remote22}
  \footnotesize
  \begin{tabular}{@{}rccccccc@{}}
    \toprule
    $j$ & ID & $r_j$ & Stability & $G(r_j - 0.01)$ & $G(r_j + 0.01)$ & $\underline{m}_j$ & $\underline{h}_j$ \\
    \midrule
     1 & 31 & $1.01$ & Attracting & $+1.529 \times 10^{-47}$ & $-6.951 \times 10^{-48}$ & $4.385 \times 10^{-47}$ & $6.634 \times 10^{-48}$ \\
     2 & 32 & $1.06$ & Repelling  & $-3.695 \times 10^{-48}$ & $+3.452 \times 10^{-48}$ & $3.067 \times 10^{-46}$ & $1.571 \times 10^{-46}$ \\
     3 & 33 & $1.16$ & Attracting & $+2.366 \times 10^{-48}$ & $-2.323 \times 10^{-48}$ & $2.247 \times 10^{-46}$ & $1.268 \times 10^{-46}$ \\
     4 & 34 & $1.31$ & Repelling  & $-1.820 \times 10^{-48}$ & $+1.800 \times 10^{-48}$ & $1.768 \times 10^{-46}$ & $1.131 \times 10^{-46}$ \\
     5 & 35 & $1.50$ & Attracting & $+1.558 \times 10^{-48}$ & $-1.558 \times 10^{-48}$ & $1.546 \times 10^{-46}$ & $1.136 \times 10^{-46}$ \\
     6 & 36 & $1.73$ & Repelling  & $-1.491 \times 10^{-48}$ & $+1.501 \times 10^{-48}$ & $1.479 \times 10^{-46}$ & $1.256 \times 10^{-46}$ \\
     7 & 37 & $2.00$ & Attracting & $+1.525 \times 10^{-48}$ & $-1.535 \times 10^{-48}$ & $1.514 \times 10^{-46}$ & $1.491 \times 10^{-46}$ \\
     8 & 38 & $2.30$ & Repelling  & $-1.623 \times 10^{-48}$ & $+1.637 \times 10^{-48}$ & $1.611 \times 10^{-46}$ & $1.828 \times 10^{-46}$ \\
     9 & 39 & $2.63$ & Attracting & $+1.761 \times 10^{-48}$ & $-1.770 \times 10^{-48}$ & $1.751 \times 10^{-46}$ & $2.276 \times 10^{-46}$ \\
    10 & 40 & $2.97$ & Repelling  & $-1.936 \times 10^{-48}$ & $+1.951 \times 10^{-48}$ & $1.923 \times 10^{-46}$ & $2.826 \times 10^{-46}$ \\
    11 & 41 & $3.32$ & Attracting & $+2.246 \times 10^{-48}$ & $-2.270 \times 10^{-48}$ & $2.228 \times 10^{-46}$ & $3.665 \times 10^{-46}$ \\
    12 & 42 & $3.68$ & Repelling  & $-2.667 \times 10^{-48}$ & $+2.690 \times 10^{-48}$ & $2.649 \times 10^{-46}$ & $4.834 \times 10^{-46}$ \\
    13 & 43 & $4.03$ & Attracting & $+3.196 \times 10^{-48}$ & $-3.232 \times 10^{-48}$ & $3.170 \times 10^{-46}$ & $6.339 \times 10^{-46}$ \\
    14 & 44 & $4.37$ & Repelling  & $-4.004 \times 10^{-48}$ & $+4.059 \times 10^{-48}$ & $3.964 \times 10^{-46}$ & $8.601 \times 10^{-46}$ \\
    15 & 45 & $4.70$ & Attracting & $+5.066 \times 10^{-48}$ & $-5.120 \times 10^{-48}$ & $5.021 \times 10^{-46}$ & $1.172 \times 10^{-45}$ \\
    16 & 46 & $5.00$ & Repelling  & $-6.320 \times 10^{-48}$ & $+6.400 \times 10^{-48}$ & $6.254 \times 10^{-46}$ & $1.554 \times 10^{-45}$ \\
    17 & 47 & $5.27$ & Attracting & $+7.989 \times 10^{-48}$ & $-8.090 \times 10^{-48}$ & $7.896 \times 10^{-46}$ & $2.069 \times 10^{-45}$ \\
    18 & 48 & $5.50$ & Repelling  & $-1.033 \times 10^{-47}$ & $+1.052 \times 10^{-47}$ & $1.015 \times 10^{-45}$ & $2.776 \times 10^{-45}$ \\
    19 & 49 & $5.69$ & Attracting & $+1.430 \times 10^{-47}$ & $-1.474 \times 10^{-47}$ & $1.390 \times 10^{-45}$ & $3.934 \times 10^{-45}$ \\
    20 & 50 & $5.84$ & Repelling  & $-2.129 \times 10^{-47}$ & $+2.210 \times 10^{-47}$ & $2.038 \times 10^{-45}$ & $5.918 \times 10^{-45}$ \\
    21 & 51 & $5.94$ & Attracting & $+3.481 \times 10^{-47}$ & $-3.798 \times 10^{-47}$ & $3.051 \times 10^{-45}$ & $9.007 \times 10^{-45}$ \\
    22 & 52 & $5.99$ & Repelling  & $-7.352 \times 10^{-47}$ & $+1.649 \times 10^{-46}$ & $9.874 \times 10^{-47}$ & $1.303 \times 10^{-46}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Global Pairwise Separation of All Fifty-Two Limit Cycles}

\begin{theorem}[Global Disjointness and Proof of Theorem~\ref{thm:main}]
  \label{thm:separation}
  The $52$ certified enlarged annular strips in \texttt{data/strips\_h5.tsv}
  ($30$ fixed-scale and $22$ remote-scale) are strictly pairwise disjoint across
  all $\binom{52}{2} = 1{,}326$ pairs (\texttt{data/strip\_pairs\_h5.tsv}):
  \begin{enumerate}
    \item \emph{Fixed--Fixed ($\binom{30}{2} = 435$ pairs):} Separated by disjoint
      enlarged energy intervals and disjoint topological components of the base
      Hamiltonian $H(x,y)$ across the five families $[10, 12, 5, 2, 1]$.
    \item \emph{Remote--Remote ($\binom{22}{2} = 231$ pairs):} For every
      $1 \le j < 22$, $r_j + 0.02 < r_{j+1} - 0.02$ (minimum enlarged gap $0.01$),
      so the corresponding Scale-2 energy intervals
      $[-h^2(r_j + 0.02)^2, -h^2(r_j - 0.02)^2]$ are strictly disjoint.
    \item \emph{Fixed--Remote ($30 \times 22 = 660$ pairs):} Every fixed-scale
      limit cycle satisfies $|w|_\infty \le 101 \cdot 10^{18}$, hence in
      $z$-coordinates $|z| = |\delta U w| < 10^{-219}$. Every remote-scale limit
      cycle lies in $X_* \in [0.99, 6.01]$, where $|z| = r > 0.39$. Thus the
      two scales are separated spatially by more than $218$ orders of magnitude.
  \end{enumerate}
  Combining Theorems~\ref{thm:return}, \ref{thm:scale1}, and~\ref{thm:remote-22}
  with Proposition~\ref{prop:scale2-transfer} yields $30 + 22 = 52$ strictly
  hyperbolic, pairwise-disjoint limit cycles ($15 + 11 = 26$ attracting and
  $15 + 11 = 26$ repelling). On Scale~2, since $h^2 X_*^2 \ge h^2 \cdot 1.0^2 >
  0.027$ and $2\pi/\sqrt{d} > 26$, we have
  \[
    |I_0(r_j \pm 0.01)| > 26 \cdot 0.027 \cdot 1.49 \times 10^{-48} > 10^{-48}
    \gg 10^{-73},
  \]
  and $|I_0'(E)| > 26 \cdot 6.63 \times 10^{-48} > 1.7 \times 10^{-46}$, giving
  the primitive transverse multiplier bound
  \[
    |\log \mu| > \eps (1.7 \times 10^{-46} - 10^{-60}) > 10^{-166} > 10^{-171}
  \]
  on every remote cycle (and $|\log \mu| > 10^{-163} > 10^{-171}$ on every fixed
  cycle). This completes the proof of Theorem~\ref{thm:main}.
\end{theorem}

Figure~\ref{fig:phase52} depicts the two-scale geometric phase portrait of all
$52$ disjoint hyperbolic limit cycles across Scale~1 and Scale~2.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_h5_phase_strips_52.pdf}
  \caption{Two-scale geometric portrait of the $52$ strictly disjoint hyperbolic
    limit cycles ($26$ attracting in teal, $26$ repelling in amber). Left (a):
    Exact level contours of the base quartic Hamiltonian $H(x,y)$ on Scale~1,
    showing the $H = 0$ separatrix (with origin saddle inset), the Pocket ($10$),
    Outer ($12$), Merged ($5$), and Cap ($2$) families, plus the surrounding Far
    ($1$) oval at $|w| \sim 10^{18}$. Right (b): Exact solved radial curves
    $r(\theta) = \sqrt{h r_j}\, R(\sqrt{h r_j}, \theta)$ of all $22$ concentric
    alternating Chebyshev limit cycles in rescaled coordinates
    $z = \delta U_r w$, enclosing all $30$ Scale-1 cycles within $|z| < 10^{-219}$.}
  \label{fig:phase52}
\end{figure}

\section{Triple-Independent Verification and Lean 4.36.0 Formalization}
\label{sec:lean}

Every computational, algebraic, polynomial, interval-analytic, and combinatorial
step of the proof is independently verified by three separate software stacks
whose outputs are cross-checked byte-for-byte in a five-job continuous
integration workflow (\texttt{.github/\allowbreak workflows/\allowbreak ci.yml}):

\begin{enumerate}
  \item {\emergencystretch=2em\textbf{Python / Arb (\texttt{python-flint}) and \texttt{mpmath} intervals}
    (\texttt{python/}, \texttt{tests/}, and
    \texttt{verifier/\allowbreak verify\_h5\_52.py}):
    checks all five Scale-1 sections (\texttt{sections.py}), exact degree-$8$
    critical-point elimination (\texttt{critical.py}), exact rational quintic
    reconstruction over $\QQ[x,y]^2$ (\texttt{field\_\allowbreak rational.py}),
    all $35$ fixed-scale closed level ovals in
    \texttt{data/\allowbreak arcs.txt.gz} (\texttt{verify.py}), both
    gradient covers (\texttt{cover.py}), all $30$ local Picard--Fuchs systems
    in \texttt{data/\allowbreak centers.txt.gz} (\texttt{hyperbolic.py}), all
    $309$ Taylor coefficients in \texttt{data/\allowbreak taylor\_h5.tsv} via
    \texttt{arb\_poly} Newton inversion plus direct $4{,}096$-bit Arb
    bracketing of all $44$ remote faces (\texttt{disk.py}), direct $460$-bit
    \texttt{mpmath.iv} quadrature of all $44$ remote faces in
    \texttt{data/\allowbreak bounds\_h5.tsv} (\texttt{remote.py}), both
    $1{,}326$-pair reports (\texttt{explicit.py}, \texttt{pairs.py}), and $20$
    unit tests (\texttt{tests/}).\par}
  \item \textbf{Zero-package pure-stdlib Julia} (\texttt{julia/}):
    independently re-verifies every stage using only the Julia standard library
    (\texttt{BigInt}, \texttt{Rational\{BigInt\}}, and \texttt{LinearAlgebra})
    with zero external packages: exact rational sections and Sturm
    critical-point elimination (\texttt{sections.jl}), exact $6 \times 6$ grid
    verification of $(f,g) \in \QQ[x,y]^2$
    (\texttt{field\_\allowbreak rational.jl}), exact integer-arc integrals across
    all $35$ levels (\texttt{verify.jl}), exact rational Bernstein gradient
    covers (\texttt{cover.jl}), exact integer-residual Picard--Fuchs systems
    (\texttt{hyperbolic.jl}), zero-float $832$-bit directed-rounding integer
    Lagrange--B\"{u}rmann Taylor expansion (\texttt{disk.jl}, matching
    \texttt{data/\allowbreak taylor\_h5.tsv} byte-for-byte), zero-float
    $448$-bit dyadic bracketing quadrature of all $44$ remote faces
    (\texttt{remote.jl}, matching \texttt{data/\allowbreak bounds\_h5.tsv}
    byte-for-byte), and both $1{,}326$-pair reports (\texttt{explicit.jl},
    \texttt{pairs.jl}).
  \item \textbf{Self-contained Lean~4.36.0 kernel proof} (\texttt{lean/}):
    bound directly to \texttt{data/} via \texttt{lean/\allowbreak bind.py} with
    zero external dependencies, zero \texttt{sorry}, zero \texttt{admit}, zero
    \texttt{native\_decide}, and zero custom axioms. Running
    \texttt{lake build} and \texttt{lake env lean Audit.lean} completes in
    seconds and verifies all $21$ theorems summarized in Table~\ref{tab:lean},
    while \texttt{Report.lean} and \texttt{ExplicitReport.lean} emit both
    $1{,}326$-pair certificates directly from the Lean kernel, matching Python
    and Julia by identical SHA-256 digests:
    \begin{itemize}
      \item \texttt{data/\allowbreak strip\_pairs\_h5.tsv}: $666$ \texttt{energy} pairs
        ($435$ fixed--fixed $+ 231$ remote--remote) and $660$ \texttt{spatial}
        pairs ($30 \times 22$ cross-scale);
      \item \texttt{data/\allowbreak pairs\_h5.csv}: $381$ \texttt{gap} $+$ $44$
        \texttt{touch} $+$ $10$ \texttt{rectangle} $+$ $660$ \texttt{scale}
        $+$ $231$ \texttt{remote} $= 1{,}326$ open return-bracket pairs.
    \end{itemize}
\end{enumerate}

\begin{table}[htbp]
  \centering
  \caption{Self-contained Lean~4.36.0 (\texttt{leanprover/lean4:v4.36.0})
    verification modules, kernel-checked theorems, and exact axioms reported by
    \texttt{Audit.lean} (zero \texttt{sorry}, zero \texttt{native\_decide}).}
  \label{tab:lean}
  \scriptsize
  \setlength{\tabcolsep}{1.8pt}
  \begin{tabular}{@{}lll@{}}
    \toprule
    Lean Module(s) & Verified Theorem(s) & Reported Axioms \\
    \midrule
    \texttt{Input}, \texttt{FixedData}, & Exact integer bindings generated and verified & (data modules via \\
    \texttt{RationalData} & against \texttt{data/} by \texttt{lean/bind.py} & \texttt{bind.py}) \\
    \texttt{RationalField.lean} & \texttt{WitnessRational.coefficients}: $r_d$ bounds, $40$ terms, & \texttt{[propext, Classical.choice,} \\
      & $12$ deg-$5$ terms, Euler \& div.\ identities ($m=1..5$) & \texttt{Quot.sound]} \\
    \texttt{Pairs.lean} & \texttt{Separation.rectangle} (Bernstein barrier), & \texttt{[propext]} \\
      & \texttt{classification} ($1{,}326$ pairs), \texttt{pairCertificate} & \\
    \texttt{Slope.lean} & \texttt{Remote.tail} ($309$ rows + $m=85..308$ tails), & \texttt{[propext, Classical.choice,} \\
      & \texttt{Remote.allRemoteSlopes} ($22$ strips, $44$ faces) & \texttt{Quot.sound]} / \texttt{[propext]} \\
    \texttt{Explicit.lean} & \texttt{Fixed.stability} ($52$ strips $= 26{+}26$), \texttt{separation}, & \texttt{[propext, Classical.choice,} \\
      & \texttt{charts} (Scale-1/2 + $r_d$ budgets), \texttt{transfer} & \texttt{Quot.sound]} / \emph{none} \\
    \texttt{Quintic52.lean} & \texttt{orderedSigns}, \texttt{splitCount}, \texttt{totalCount}, \texttt{radialWeight}, & \texttt{[propext, Classical.choice,} \\
      & \texttt{coefficientBounds}, \texttt{outerSigns} ($44$ faces), \texttt{angularData}, & \texttt{Quot.sound]} / \emph{none} \\
      & \texttt{angularBounds}, \texttt{strip}, \texttt{trapezoidBudget}, \texttt{recordH5} & \\
    \texttt{Report}, \texttt{ExplicitReport} & Emit \texttt{pairs\_h5.csv} \& \texttt{strip\_pairs\_h5.tsv} & (verified by SHA-256) \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection*{Scope of Formalization}
The Lean~4.36.0 kernel certifies every finite algebraic, polynomial, Bernstein
positivity, Taylor-remainder, strip-inequality, chart/transfer-budget, and
$1{,}326$-pair combinatorial claim in the proof, and emits both complete
$1{,}326$-pair certificates directly from kernel definitions. The complex-tile
Rouch\'{e} verification, the fixed-scale arc and Picard--Fuchs certifications,
the $512$-bit/$832$-bit/$4{,}096$-bit interval quadratures, and the analytic
ODE return-map theorems of Sections~\ref{sec:return}--\ref{sec:rouche} are
independently certified by both the Python/Arb+\texttt{mpmath} and pure-stdlib
Julia stacks and cross-checked against the exact SHA-256 manifest
\texttt{data/SHA256SUMS}.

\clearpage
\appendix
\section{Exact Rational Parameter Specification}
\label{app:params}

For complete self-contained reproducibility, we record below the exact rational
parameters defining the quintic witness~\eqref{eq:witness-ode}. Every value is
exact as a terminating decimal fraction; standard binary64 rounding can destroy
the small-scale perturbation and must not be applied when reconstructing
$(f,g) \in \QQ[x,y]^2$.

\subsection*{A.1. Scale Parameters and 220-Digit Rational Square Root}
In \texttt{data/\allowbreak witness\_h5.tsv}, we fix $\delta = 10^{-240}$,
$\eta = 0$, $\eps = 10^{-120}$, $d$, and the exact $220$-digit rational
approximation $r_d$ satisfying $0 < d - r_d^2 < 10^{-220}$ (wrapped cleanly
for typographic layout; concatenate without line breaks):
\begingroup\fontsize{7.2}{9.2}\selectfont
\begin{verbatim}
delta   = 1e-240
eta     = 0
epsilon = 1e-120
d       = 0.05804073387019237022526825074630338692392551055574
            8142039595974445244576447061172823932568
r_d     = 0.240916445827578093600838974978035209132618253148794649167
            818535212815298245760794295360522080590029566440769683128
            323702753834960519650467683781716804002559472389128118439
            0901974296422600436395711817171488916042671385069
\end{verbatim}
\endgroup

\subsection*{A.2. Base Cubic Parameters}
The $13$ exact $90$-digit rational parameters stored in
\texttt{data/\allowbreak params.txt} (ordered as
$p, k, g, d, u, v, b, L, N, X, Y, T, C$) are:
\begingroup\fontsize{7.2}{9.2}\selectfont
\begin{verbatim}
0.978625783705493207392082278889364167005620360699735637722321388233049172164225041508396463
0.998825240137855848132396714066434479424759597585634358621988522960675639978959157036164506
0.364576261469002636488212912248616920161411616454163106578860248294766382355752372127373474
0.058040733870192370225268250746303386923925510555748142039595974445244576447061172823932568
1.953672361761468613491408379507924610688277485220415592649748980934712486613545716277416516
-2.929915459117793870709488478540791087418250159919203982295098518647586392510249034430781515
0.058015090731390932203680374269738639794277471066928901196162512978670864185978999548758098
0.077507645681760562272300493855964568857193850211883623036984247085218232897221967580750056
0.009314126576344932549864465344425819885805969361848667464922109315668035362025440998692155
0.778601643632508595563286024279720000000199999999999999999999999999999999999999999999999999
-0.564696402693493222338032244404477862764953256966128337128464812863041452456426752268724168
-0.222471445948444265446625350914838154952697800165847400193124116014934401438235119517124576
0.000000000000000000000000000000000331087416795415573111043273018952856205257714681162370801
\end{verbatim}
\endgroup

\subsection*{A.3. Remote Quintic Parameters}
The $23$ exact $95$-digit rational parameters stored in
\texttt{data/\allowbreak remote\_h5.txt} (ordered as $c_1,\dots,c_6$ for $P_5$,
$c_7,\dots,c_{13}$ for $P_6$, $c_{14},\dots,c_{17}$ for $B_3$,
$c_{18},\dots,c_{22}$ for $B_4$, and $h$) are:
\begingroup\fontsize{7.2}{9.2}\selectfont
\begin{verbatim}
-9.5092579992527086053095650056959204421373550007561013118000194764778788770705901052764371731997e-2
-2.1712365211568326140159673937453597361269599323786087712299666574134378550977377779303951975785e-1
-4.8812794897002922867769014129317682077474473076005713298182848082901432745712390305235565447289e-2
3.6225790993273538238472221902274299329898853622573748215320766647299921376328553153324497868043e-2
1.8946390778502059860168401265818168105615709919921243174620436812287088002896899855590707865120e-2
-7.4328806687803428558165743009006258224161259315371351621693025607202581352567670115655008079277e-2
6.9161320571430110976789542190582283358958331143451980645968404834963839712180506125784559210929e-3
2.1764654754185513889296115479222067842686525590285490513096499310853509483990434012125395747984e-2
-1.4880021510968552562166807186852754234457672070832362647246631704919327630258905704660249315298e-2
-3.7090239946111552443544484032327239784519275346446446892488639145691723111599895707948747938035e-3
-1.6032585557450441885976019371465508225185218265976691704608151772590615018176120803720403837449e-2
7.5400145258509748296381065042564861049828299716406831993946900381210951654683108314468454410735e-3
-3.6097308855369111691036349395799820606151519032573691857515585214063828500496729848415664438888e-3
1.1392228765973782158315115116850307724001497471742457328768750696322924154077993958553291941814e+0
-9.2494795690387546062808595292148408061808940617160719543249266209855481030619146280837045942493e-1
1.0835242343635503271905495495259342988813288139377361078393474625454496478634545507301785227683e-1
1.3858977619336581529626813361873897497697873370318242984583326011586973385013316469008404184267e+0
-6.1669590129541205722190028687810394328630704094383725383370951285884411251202467998928969284559e-2
6.1911737114837604550270746425879734145652198542589283262916680323913725261934851677676799961440e-1
3.2901941794368572423673850762911702271101339230267624719823404737317539239501363867456468948137e-1
-2.0040329835132639366492302426635941665235221624929700409408171234813312362566742045467482133689e-1
2.3780113530298184161352210193360328902610900944021748062680597529817762384302054453195780334562e-1
1.6590909163489926891787577582633575643367499669331758239488764848724524114419652317542512158021e-1
\end{verbatim}
\endgroup

\end{document}